\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\hypersetup{pdftitle={Logarithmic bounds for finite Gleason tests},pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sph}{\mathcal S}
\newcommand{\A}{\mathcal A}
\newcommand{\Z}{\mathcal Z}
\newcommand{\half}{\tfrac12}
\newcommand{\pole}{\{e\}}
\newcommand{\logp}{\log_2^{+}}
\newcommand{\Estar}{E_*}
\title{Logarithmic bounds for finite Gleason tests}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\vspace{-1em}
\begin{abstract}
Fix a ray $e$ of probability one in $\R^3$. For any ray $z$ we construct
a set of $O(\log(1/\eps))$ rays on which normalization on orthogonal
triples forces $p(z)$ to lie within $\eps$ of $|\langle z,e\rangle|^2$.
A matching lower bound holds for every fixed $z$ strictly between pole
and equator. The same order holds in each fixed real or complex
dimension at least three.

The proof compares differences of probabilities along parallel chords.
Exchanging two perpendicular directions squares the geometric error.
With errors at most $\delta$ in the triple sums and at the pole,
$O(\log(1/\delta))$ rays suffice for an error of order $\sqrt\delta$
at the target. Calibrating two further bisectors reduces this to order
$\delta$. Both rates are sharp in the worst case over $z$.
For the linear bound we construct
Pitowsky's Wondergraph explicitly and use its signed contraction
to reduce the problem to at most six full binary evaluations.
\end{abstract}

{\small\tableofcontents}
\clearpage

\section{Introduction}\label{s:first}

Fix two rays $e$ and $z$ in $\R^3$. If $e$ has probability one, Gleason's
theorem determines the probability of $z$ from normalization on all
orthogonal triples \cite[Theorem~3.5]{Gleason}. For unit representatives
the answer is
\[
                         t(z)=|\langle z,e\rangle|^2 .
\]
Indeed, a positive operator of trace one with expectation one at $e$
must be the orthogonal projection onto $e$.
A single triple through $e$ already gives the answer for either of the
other two rays in that triple. For $0<t(z)<1$ the situation changes.
On \emph{every} finite set containing $e$ and $z$ there are two assignments
that both give $e$ probability one and differ at $z$. This holds even when $t(z)$ is
rational.

Hrushovski and Pitowsky \cite[discussion of F4]{HP} showed by compactness
that the range of allowed values at a prescribed $z$ can be made arbitrarily
short on a suitable finite set. We determine the order of the number of
rays needed to do this. The geometry of the set may depend on $z$ and
on the desired accuracy. All its rays are chosen before any probabilities
are assigned.

\subsection{The number of rays}

Write $[v]$ for the line through a nonzero vector $v$. We use a unit
vector and its ray interchangeably when the choice of sign is immaterial.
A \emph{table} is a finite set $\Gamma$ of rays, with the orthogonal
triples it contains. A state on $\Gamma$ is a map $p:\Gamma\to[0,1]$
whose sum on each such triple is one. A ray occurring in several triples
has a single value. The restriction of $t$ to any table is a state.

Take an orthonormal basis $e=e_1,e_2,e_3$ and put
\[
 b_{ij}=[e_i+e_j],\qquad
 \A=\{e_1,e_2,e_3,b_{12},b_{13},b_{23}\}.
\]
For a finite set $S$ of reference rays let $m_S(z,\eps)$ be the least number
of distinct rays in a table containing $S\cup\{z\}$ such that
\[
       p|_S=t|_S\quad\Longrightarrow\quad |p(z)-t(z)|\le\eps
\]
for every state on the table. If no such table exists, put
$m_S(z,\eps)=+\infty$. Write $m_S(\eps)=\sup_z m_S(z,\eps)$.

\begin{theorem}\label{th:main}
Let $0<\eps<1/4$ and $n=\lceil\log_2(1/\eps)\rceil$. Then
\begin{align*}
 1+2\log_3(1/\eps)&\le m_{\pole}(\eps)
                 \le 200\,000(4n+28),\\
 6+2\log_3(1/(2\eps))&\le m_{\A}(\eps)
                 \le 200\,000(4n+28).
\end{align*}
For each fixed $z$ with $0<t(z)<1$,
$m_{\pole}(z,\eps)=\Theta(\log(1/\eps))$ as $\eps\downarrow0$.
The same assertion holds for $m_{\A}(z,\eps)$ whenever the orthogonal
projection of $e$ onto $z$ has an irrational coordinate in the given basis.
\end{theorem}

The projection determines the ray away from the equator. Thus the last
condition leaves at most countably many interior rays untreated. Some
exceptions are necessary for $\A$, since $b_{12}$ itself is calibrated.
The lower bounds come from the denominators of vertices of a polytope.
The upper bounds count rays only. They give no bound of the same order
on the bit length of the coordinates or on the number of observations
needed to estimate a probability.

\subsection{Stability and signed functions}

For $\delta\ge0$ call $p:\Gamma\to[0,1]$ a \emph{$\delta$-state} if
\[
                |p(x)+p(y)+p(w)-1|\le\delta
\]
on every orthogonal triple in $\Gamma$. A calibration at $a$ means
$|p(a)-t(a)|\le\delta$. These errors allow a residual in each equation.
If different occurrences of a ray are assigned different variables,
an additional assumption relating those variables would be needed.

\begin{theorem}\label{th:stable}
For every $z$ and integer $n\ge1$, each of the following two bounds
can be enforced on a table of at most $200\,000(4n+28)$ rays containing
$\A\cup\{z\}$. The tables depend only on $z$, the reference frame and $n$.
For every $\delta$-state with the indicated calibrations one has
\begin{align}
 |p(z)-t(z)|&\le 2^{-n}+90\,000\cdot 2^n\delta
                 &&\text{at $e$ alone}, \label{eq:pole}\\
 |p(z)-t(z)|&\le 2^{-n}+5\,000(42+\lceil\log_2(2n+17)\rceil)\delta
                 &&\text{at $e,b_{12},b_{13}$}. \label{eq:bound}
\end{align}
All rays can be constructed by arithmetic, square roots and comparisons
from unit representatives of the input rays and the frame.
\end{theorem}

With $2^{-n}$ comparable to $\sqrt\delta$, \eqref{eq:pole} gives an
error of order $\sqrt\delta$. This order is necessary at every fixed
interior target, even with exact triple sums. Write a unit representative
of $z$ as $\sqrt t\,e+\sqrt{1-t}\,u$ with $u$ a unit vector orthogonal
to $e$. The Born probabilities of $\sqrt{1-\delta}\,e+\sqrt\delta\,u$
miss the pole value by $\delta$ and satisfy
\[
 p(z)-t=2\sqrt{t(1-t)\delta(1-\delta)}+(1-2t)\delta .
\]
With the two bisectors calibrated, taking $2^{-n}$ comparable to
$\delta$ in \eqref{eq:bound} gives $O(\delta\log\log(1/\delta))$.
We can remove the iterated logarithm at the cost of a much larger
absolute constant in the table size.

\begin{theorem}\label{th:uniform}
There are absolute constants $A_0,A_1$ such that for every ray $z$
and $0<\eps<1/4$ one can construct a table containing $\A\cup\{z\}$
of at most $A_0\log(1/\eps)$ rays on which
\[
                       |p(z)-t(z)|\le\eps+A_1\delta
\]
for every $\delta\ge0$ and every $\delta$-state calibrated at
$e,b_{12},b_{13}$.
\end{theorem}

The role of positivity is especially clear at the equator. From $p(e)=1$
we get $p(x)=0$ for any $x\perp e$ by inserting one triple. For a signed
function of triple sum zero, vanishing at $e$ only makes the other two
values opposite. Hrushovski and Pitowsky \cite[Corollary~2]{HP} proved
a uniform finite contraction for signed functions vanishing on $\A$.
Pitowsky \cite[Theorem~4 and Problem~1]{Pitowsky} called the resulting
configuration a Wondergraph and asked for an explicit construction.
We give one in Section~\ref{s:signed}.

\begin{theorem}\label{th:signed}
For every ray $z$ in $\R^3$ one can construct a table $W(z)$ containing
$\A\cup\{z\}$, with at most $9+2(13\,000)^{4700}$ rays, such that
every real function $f$ on $W(z)$ which vanishes on $\A$ and sums to
zero on each orthogonal triple satisfies
\[
                    |f(z)|\le\half\max_{x\in W(z)}|f(x)|.
\]
The cardinality can be chosen independent of $z$.
\end{theorem}

The two constructions begin with the same sphere. A ray $x$ gives a
point $X$ by projecting $e$ onto $x$. Its height is $t(x)$, and an
orthogonal triple decomposes $e$ into three such points. For positive
states we move a pair of points by a common summand. This preserves the
difference of their probabilities. Comparing two placements of the pair
then leads to a second, much shorter displacement. For signed functions
we instead change the pole. A positive value at one pole forces a still
larger value at one of finitely many other poles.
Section~\ref{s:uniform} combines the two arguments to prove
Theorem~\ref{th:uniform}.

\section{The range of a finite table}\label{s:check}

Fix a table of $m$ rays and prescribe the exact values on $S=\pole$ or
$S=\A$. Write $s=|S|$ and take $Q=1$ or $2$, respectively, so that
$Qt(a)$ is integral for $a\in S$. The possible values of $p(z)$ form
a closed interval $I_z$ containing $t(z)$.

\begin{lemma}\label{l:vertex}
Each endpoint of $I_z$ is a rational number with denominator at most
$Q\,3^{(m-s)/2}$. If $I_z$ has positive length, then
$|I_z|\ge Q^{-2}3^{-(m-s)}$.
\end{lemma}
\begin{proof}
Maximize or minimize $p(z)$ at a vertex of the polytope cut out by the
triple equations, the calibrations and the box constraints. The $s$
calibration rows are independent coordinate vectors. Complete them to
a basis of active rows. The remaining rows have Euclidean norm at most
$\sqrt3$, so the absolute determinant of this integral matrix is at
most $3^{(m-s)/2}$ by Hadamard's inequality. Cramer's rule gives the
denominator bound. Two distinct fractions with denominators at most
$B$ are separated by at least $B^{-2}$.
\end{proof}

For $t(z)>0$ the upper endpoint is positive. If the table achieves
accuracy $\eps$, then
\[
              \frac{1}{Q\,3^{(m-s)/2}}\le \max I_z\le t(z)+\eps .
\]
Taking the supremum of the resulting lower bound on $m$ over rays with
$t(z)$ tending to zero proves both worst-case lower bounds in
Theorem~\ref{th:main}. The table is free to change with the ray.

\subsection{Perturbations at a fixed ray}

Let $P_x$ be the orthogonal projection onto $x$, and put $X_x=P_xe$.
If $x,y,w$ are mutually orthogonal, then
\begin{equation}\label{eq:resolution}
                         X_x+X_y+X_w=e .
\end{equation}
We seek a real function $g$ of triple sum zero which vanishes on $S$
and wherever $t$ equals zero or one, but has $g(z)\ne0$.
On a finite table both $t+\lambda g$ and $t-\lambda g$ then take
values in $[0,1]$ for all sufficiently small $\lambda>0$.
This is the only point where the size of the perturbation matters.

When $S=\pole$ and $0<t(z)<1$, put $v=X_z-t(z)e$ and
$g(x)=v\cdot X_x$. By \eqref{eq:resolution} the triple sum is
$v\cdot e=0$, and $g(z)=|v|^2>0$. At a pole or an equatorial ray,
$X_x$ is $e$ or $0$, respectively.

For $S=\A$, suppose the $i$th coordinate of $X_z$ is irrational.
In the rational vector space spanned by $1$ and the $i$th coordinates
of all $X_x$ on the table, choose a $\Q$-linear functional $\ell$
with $\ell(1)=0$ and $\ell((X_z)_i)=1$. These prescriptions are
consistent by irrationality. Every $X_a$ for $a\in\A$ has rational
coordinates. Hence $g(x)=\ell((X_x)_i)$ has all the required properties,
again by \eqref{eq:resolution}. This use of additivity over $\Q$ is
related to the unbounded frame functions discussed in
\cite[after Corollary~2]{HP}.

In either case Lemma~\ref{l:vertex} gives
\begin{equation}\label{eq:fixed}
                 m\ge s+\log_3\frac{1}{2Q^2\eps},
\end{equation}
since the interval has length at most $2\eps$. The proof explains why
an argument based solely on the irrationality of $t(z)$ would miss
many targets.

\subsection{Certificates from triple sums}

The same polytope gives a convenient way to check a bound on any
particular table. Let $A$ have one incidence row for each triple used,
and let $[l_i,u_i]$ be the allowed interval at ray $i$, including any
calibration. Write $\mathbf e_z$ for the coordinate vector at $z$.
For an integer vector $y$ indexed by the rows, an integer $q>0$ and
$\sigma=\pm1$, put $r=\sigma q\mathbf e_z-A^{\mathsf T}y$. Then
\begin{equation}\label{eq:dual}
 \sigma q p(z)\ge \sum_j y_j-\delta\sum_j|y_j|
                         +\sum_i\min\{r_i l_i,r_i u_i\}.
\end{equation}
Indeed, $\sigma q p(z)=y^{\mathsf T}Ap+r^{\mathsf T}p$.
For rational input bounds this certificate can be checked entirely
in integers after clearing denominators.

For example, take $z=[e_1+e_2+e_3]$, $w=[e_1+e_2-2e_3]$ and
$r_0=[e_1-e_2]$. The triples $(z,w,r_0)$ and $(b_{12},e_3,r_0)$
give, on subtraction,
\[
              p(z)+p(w)\le p(b_{12})+p(e_3)+2\delta .
\]
With calibrations on $\A$ this yields $p(z)\le1/2+4\delta$.
Here \eqref{eq:dual} uses $y=(-1,1)$, $q=1$ and $\sigma=-1$.
The cancellation of the common ray $r_0$ is also the basic operation
in the construction below.

\section{Addition on a sphere}\label{s:sphere}

The point $X_x=P_xe$ satisfies $|X_x|^2=e\cdot X_x=t(x)$.
Thus it lies on the sphere with diameter $[0,e]$,
\[
              \Sph=\{X\in\R^3:|X|^2=e\cdot X\}.
\]
Every nonzero $X\in\Sph$ recovers its ray $[X]$. All equatorial rays
give the same point $0$. Write $P(X)=p([X])$ for $X\ne0$ and set
$P(0)=0$. This last value is a convention. To test an actual ray
$x\perp e$ we insert $(e,x,[e\times x])$, which gives $p(x)\le2\delta$
by positivity and the calibration at $e$.

In Sections~\ref{s:sphere}--\ref{s:recover} we assume only this pole
calibration until another is specified. To \emph{enforce} an estimate
means to include the rays of the indicated triples. We count all rays
used, even if some have been counted before. Any further triples in their
union preserve the estimate, and $t$ satisfies them all.

\begin{lemma}\label{l:plus}
Each of the following estimates can be enforced using at most nine
rays, including the nonzero arguments.
\begin{align}
 |P(X)+P(e-X)-1|&\le3\delta
                       &&(X\in\Sph),\label{eq:comp}\\
 |P(X)+P(Y)-P(X+Y)|&\le4\delta
                       &&(X,Y,X+Y\in\Sph).\label{eq:plus}
\end{align}
\end{lemma}
\begin{proof}
For $X\ne0,e$ use the triple $[X],[e-X],[e\times X]$ and the equatorial
test for its last ray. The endpoints follow from the pole calibration.
For the second estimate, membership of $X,Y,X+Y$ in $\Sph$ gives
$X\cdot Y=0$. If none of $X,Y,e-X-Y$ vanishes, their rays form a
triple. Subtract \eqref{eq:comp} for $X+Y$ from its sum. When $X+Y=e$
use \eqref{eq:comp} and $|P(e)-1|\le\delta$. A zero summand gives equality.
\end{proof}

\subsection{Splitting a height and descending to a lower one}

Call $e\cdot X$ the height of $X$. A point of height $t$ has the form
\[
                X(t,u)=te+\sqrt{t(1-t)}\,u,
                \qquad u\perp e,\quad |u|=1 .
\]
The direction $u$ specifies its azimuth. Given $0<a<t\le1$, take
$Y=X(a,v)$ with
\begin{equation}\label{eq:split}
                u\cdot v=\sqrt{\frac{(1-t)a}{(1-a)t}}
                \qquad (t<1).
\end{equation}
At $t=1$ choose any $v$. Then $X(t,u)\cdot Y=a$, so $X(t,u)-Y$ lies
on $\Sph$ at height $t-a$. A split into equal heights $a=t/2$ has
azimuths displaced by $\pm\alpha$ from the parent, where
$\cos\alpha=\sqrt{(1-2a)/(2-2a)}$. At the pole the two azimuths are
opposite and we may choose their midpoint freely.

We also need to prescribe both the lower height and its azimuth.
The descent argument of Cooke, Keane and Moran
\cite[\S\S4--5]{CKM} and Hrushovski and Pitowsky \cite{HP} has a
useful quantitative form. In the plane $e\cdot x=1$ the ray of
$X(t,u)$ meets the plane at $e+\rho(t)u$, where
\[
                         \rho(t)=\sqrt{(1-t)/t}.
\]
A step from $A$ to $B$ on the sphere is a \emph{tangent step} if the
segment in the plane is tangent at its starting point to the circle
about $e$. For an azimuth increment $\theta$ this means
$\cos\theta=\rho(t_A)/\rho(t_B)$. By \eqref{eq:split},
$A-B\in\Sph$, so \eqref{eq:plus} gives $P(B)\le P(A)+4\delta$.
A zero step may be omitted.

\begin{lemma}\label{l:spiral}
Let $0<t_B<t_A<1$, and let $\phi\in[-\pi,\pi]$ be the signed change
of azimuth. For an integer $k\ge2$, at most $k$ tangent steps suffice if
\[
      |\phi/k|<\pi/2,\qquad
      d:=\rho(t_A)/\rho(t_B)\le\cos^k(\phi/k).
\]
In particular, $32$ steps suffice whenever $t_A\ge 3t_B/2$.
\end{lemma}
\begin{proof}
Set $\theta=\phi/k$. With all increments equal to $\theta$ we get
the required azimuth. To adjust the final radius without changing that
azimuth, replace the first two increments by $\theta+b,\theta-b$,
where
\[
        \sin^2 b=\cos^2\theta-d/\cos^{k-2}\theta,\qquad
        0\le b<\pi/2-|\theta|.
\]
The right side lies in $[0,\cos^2\theta)$, and the product of the
$k$ cosines is now $d$. Divide the radius at each step by the
corresponding cosine. For the last assertion use
$d\le\sqrt{2/3}$ and
$\cos^{32}(\pi/32)\ge1-\pi^2/64>\sqrt{2/3}$.
\end{proof}

In the positive construction we use this lemma with $k=32$. The sine and cosine
of $\theta$ are obtained by successive angle bisections, choosing a
fixed semicircle in case of antipodal azimuths. The correction $b$
then requires only square roots and arithmetic. This is why the use
of angles introduces no extra operation in Theorem~\ref{th:stable}.

\subsection{One chain for all small heights}

Fix a positive integer $L$ and put $w=4^{-L}$. We first bound the
probability at $X(w,e_2)$, which will be shared by all comparisons near
the equator. For $t=w,4w,\ldots,1/4$ split $X(4t,e_2)$ into two
children at height $2t$. From each child descend to $X(t,e_2)$.
Each descent costs at most $128\delta$ in error. Adding the two
inequalities and using \eqref{eq:plus} gives
\[
           P(X(t,e_2))\le\half P(X(4t,e_2))+130\delta .
\]
Iteration gives $P(X(w,e_2))\le2^{-L}+260\delta$. A final descent from
this common point enforces
\begin{equation}\label{eq:tiny}
 0\le P(X)\le B_L:=2^{-L}+388\delta
                  \qquad(e\cdot X\le4^{-L}/3).
\end{equation}
The case $X=0$ uses the convention above. The common chain uses at most
$9(1+2\cdot32)L<1000L$ rays, and each application of
\eqref{eq:tiny} uses at most $9\cdot32$ more.

\section{Comparing parallel chords}\label{s:move}

For the Born assignment the difference $P(X)-P(Y)$ is $e\cdot(X-Y)$.
In particular it depends only on the displacement. To recover this
property for a finite table we start with a more limited observation.
If $X,Y$ and their translates $X+H,Y+H$ all lie on $\Sph$, and
$H$ itself lies on $\Sph$, then \eqref{eq:plus} cancels the added
probability $P(H)$ in the difference. The issue is to find useful
translations with this extra property.

\subsection{A reflection and an exchange of directions}

In centered coordinates $U=2X-e$ write
$g(U)=P((e+U)/2)-1/2$ for $|U|=1$. By \eqref{eq:comp} we can enforce
$|g(U)+g(-U)|\le3\delta$. Fix a displacement $D$ with $0<d=|D|<1$.
The possible endpoints and the associated difference are
\[
 X_\pm=\frac{e+V\pm D}{2},\qquad
 V\perp D,\quad |V|=r=\sqrt{1-d^2},\qquad
 K_D(V)=g(V+D)-g(V-D).
\]
We call $V$ the placement of the chord. Put
\[
 \nu=D/d,\qquad c=e\cdot\nu,\qquad B=e-c\nu,\qquad a=|B|=\sqrt{1-c^2}.
\]
Thus $B$ is the projection of $e$ onto the plane of placements.
Replacing $V$ by $-V$ changes $K_D(V)$ by at most $6\delta$,
so we may first arrange $V\cdot B\ge0$.

\begin{lemma}[Transport]\label{l:move}
Suppose $a>0$ and $V\cdot B\ge0$. Let $V'$ be the reflection of $V$
in the line $\R(V+B)$ in $D^\perp$. Two additions enforce
$|K_D(V')-K_D(V)|\le8\delta$. For the oriented angles $\theta,\theta'$
of $V,V'$ from $B$ in this plane,
\begin{equation}\label{eq:k}
 \tan(\theta'/2)=\frac{r-a}{r+a}\tan(\theta/2),\qquad
 |\theta'|\le2\arctan\kappa,\qquad
 \kappa=\frac{|r-a|}{r+a}.
\end{equation}
\end{lemma}
\begin{proof}
Put $H=(V'-V)/2$. Reflection gives $(V+B)\cdot H=0$, while
$|V'|=|V|$ gives $V\cdot H=-|H|^2$. As $H\perp D$, it follows that
$e\cdot H=B\cdot H=|H|^2$. This is exactly the missing condition
$H\in\Sph$. Both endpoints move by $H$, so subtract the two instances
of \eqref{eq:plus}.

Identify $D^\perp$ with the complex plane, taking $B=a$.
Reflection across the line of $a+r e^{i\theta}$ gives
\[
          e^{i\theta'}=
           \frac{r+a e^{-i\theta}}{a+r e^{-i\theta}} .
\]
Taking the quotient of the difference and the sum of numerator and
denominator gives \eqref{eq:k}, since $|\theta|\le\pi/2$.
\end{proof}

For a fixed $D$, successive reflections have the same factor $\kappa$.
A comparison of \emph{two} placements gives us a choice of displacement.
Indeed, put $E=(V+W)/2$ and $F=(V-W)/2$. The vectors $D,E,F$ are
pairwise perpendicular and their squared lengths sum to one. For
$F\ne0$, the same four points form a rectangle with sides parallel
to $D$ and $F$. Taking differences in either order gives
\begin{equation}\label{eq:T}
 K_D(E+F)-K_D(E-F)=K_F(E+D)-K_F(E-D).
\end{equation}
Both sides expand to
\[
 g(E+D+F)-g(E-D+F)-g(E+D-F)+g(E-D-F).
\]
Thus one can exchange the roles of displacement and separation
without testing any additional triple.

Choose signs for $V,W$ separately and transport them to $V',W'$.
Form $E'=(V'+W')/2$ and $F'=(V'-W')/2$. If $F'=0$ the transported
differences agree. Otherwise make the exchange
\begin{equation}\label{eq:switch}
       D_{\rm new}=F',\qquad
       V_{\rm new}=E'+D,\qquad W_{\rm new}=E'-D .
\end{equation}
By \eqref{eq:T} the exchange itself is exact. The sign choices cost
at most $12\delta$ and the transports at most $16\delta$, so a full
stage changes the difference of differences by at most $28\delta$.

\begin{lemma}[Quadratic decay]\label{l:quad}
Put $q=\max(d,|c|)$. If $\kappa\le1/5$ and the exchange does not
terminate, then
\[
 q_{\rm new}\le2\kappa,\qquad
 \kappa_{\rm new}\le\frac{\kappa^2}{1-4\kappa^2}\le2\kappa^2 .
\]
\end{lemma}
\begin{proof}
Let $\theta',\psi'$ be the angles of $V',W'$. Subtracting the two
radius vectors shows that
\[
 |F'|=r\left|\sin\frac{\theta'-\psi'}2\right|,\qquad
 \frac{|e\cdot F'|}{|F'|}=a\left|\sin\frac{\theta'+\psi'}2\right|.
\]
Both quantities are at most $2\kappa$ by \eqref{eq:k}. In particular
the next chord has length less than one and $a_{\rm new}>0$.
For any such chord,
\[
               \kappa=\frac{|d^2-c^2|}{(r+a)^2}.
\]
For the new chord the numerator is at most $4\kappa^2$ and each
summand in the denominator before squaring is at least
$\sqrt{1-4\kappa^2}$. This proves the estimate.
\end{proof}

\subsection{The cost at each scale}

For the rest of the positive construction fix $n\ge1$ and set
\[
             k=n+2,\qquad L=2k+9,\qquad N=2L+2=4n+28 .
\]
There will be $N$ binary places. For $1\le j\le N$ let
\begin{equation}\label{eq:hj}
\begin{aligned}
 s_j&=\min\{1/\sqrt2,2^{(1-j)/2}\},&
 h_j&=3+\left\lceil\logp\frac{L+4}{j}\right\rceil,\\
 E_j&=4\cdot2^{-L}+(1600+28h_j)\delta,&
 C_j&=2000+100h_j ,
\end{aligned}
\end{equation}
where $\logp x=\max(0,\log_2 x)$. A vector perpendicular to $e$
will be called horizontal.

\begin{prop}\label{p:chord}
Let $X,Y,Z,T\in\Sph$ with $X-Y=Z-T=D$ horizontal and $|D|\le s_j$.
In addition to the common chain of \eqref{eq:tiny}, at most $C_j$
rays suffice to enforce
\begin{equation}\label{eq:chord}
                |P(X)-P(Y)-P(Z)+P(T)|\le E_j .
\end{equation}
\end{prop}
\begin{proof}
The assertion is immediate for $D=0$. Otherwise start with
$V=X+Y-e$, $W=Z+T-e$. Since $c=0$ initially,
\[
 \kappa_0=\frac{d^2}{(1+\sqrt{1-d^2})^2}\le3-2\sqrt2<1/5,
 \qquad
 2\kappa_0\le\frac{4\cdot2^{-j}}{(1+1/\sqrt2)^2}\le2^{-j/2}.
\]
By Lemma~\ref{l:quad}, $2\kappa_{i+1}\le(2\kappa_i)^2$.
After $\ell\ge1$ exchanges we therefore have
$q_\ell\le(2\kappa_0)^{2^{\ell-1}}$. Unless we have stopped earlier,
$h_j-1$ exchanges therefore give $q\le2^{-L-4}$, since
$j2^{h_j-3}\ge L+4$.

Choose signs and transport both placements once more. With $b=B/a$
we have $|b-e|\le\sqrt2|c|$, $1-r\le d^2$ and
$|V'-rb|\le2\kappa$ by \eqref{eq:k}. Consequently
\[
                  |V'\pm D-e|\le2\kappa+d^2+\sqrt2|c|+d\le5q,
\]
using $\kappa\le q^2$ at this stage. The same holds for $W'$.
The four complementary points on $\Sph$ have height at most
$25q^2/4\le4^{-L}/3$. By \eqref{eq:comp} and \eqref{eq:tiny} each
final probability differs from one by at most $B_L+3\delta$.
The total error is at most $28h_j\delta+4(B_L+3\delta)\le E_j$.

Each stage uses four additions and at most four complement tests.
A complement uses at most five rays, so even counting endpoints
these operations cost fewer than $100$ rays per stage. The four
final descents, their complements and the original endpoints cost
fewer than $2000$ more.
\end{proof}

The gain in the exchange is visible in the sum
\begin{equation}\label{eq:sum}
               \sum_{j=1}^N h_j\le6N,\qquad
               \sum_{j=1}^N C_j\le2600N .
\end{equation}
Indeed $h_j\le4+\log_2(N/j)$ and the sum of the logarithms is at
most $\int_0^N\log_2(N/x)\,dx=N/\log 2$. The longest chords may
require order $\log N$ stages. For a chord at place $j$ the initial
error already has an exponent proportional to $j$, and each exchange
doubles that exponent.

\section{Recovering one probability}\label{s:recover}

Let $R$ be the half-turn about $e$. For a horizontal unit vector $u$ put
\[
 G(t,u)=\frac{P(X(t,u))+P(X(t,-u))}{2},\qquad G(t)=G(t,e_2).
\]
For a horizontal $D$ with $|D|\le1$ put
\[
 \tau(D)=\frac{1-\sqrt{1-|D|^2}}2,\qquad
 H(D)=P(\tau(D)e+D/2)-P(\tau(D)e-D/2).
\]
The two arguments are on $\Sph$. Of the two latitudes on which $D$
is a diameter, we have chosen the lower one. In particular $H$ is odd.

Let $X=X(t,u)$ and $D=X-RX=2\sqrt{t(1-t)}\,u$. If $t\le1/2$, then
$P(X)-P(RX)=H(D)$. If $t>1/2$, the two points defining $H(D)$ are
$e-RX$ and $e-X$. Thus in both cases
\begin{equation}\label{eq:recovery}
           |P(X)-G(t,u)-\half H(D)|\le3\delta .
\end{equation}
For the Born assignment $G(t,u)=t$ and $H(D)=0$. We recover these
two values separately by additions on an interval.

\subsection{The mean and the horizontal difference}

\begin{lemma}\label{l:g}
If $0\le a,b\le2^{-j}$, one can enforce
\begin{align}
 |G(a,u)-G(a,v)|&\le E_j/2,\label{eq:gorient}\\
 |G(a+b)-G(a)-G(b)|&\le E_j+4\delta.\label{eq:gadd}
\end{align}
The first estimate uses one chord comparison and holds for all
$a\in[0,1]$ when $j=1$. The second uses two comparisons and two additions
on $\Sph$.
\end{lemma}
\begin{proof}
Replace $v$ by $-v$ if necessary to make $u\cdot v\ge0$. This leaves
the mean unchanged. For $X=X(a,u)$ and $Y=X(a,v)$,
\[
        X-Y=RY-RX,\qquad |X-Y|\le\sqrt{2a(1-a)}\le s_j .
\]
The last bound holds for all $a$ when $j=1$. Compare the two chords
and divide by two. Next split $X(a+b,e_2)$ at heights $a,b$ as in
\eqref{eq:split}, and apply $R$ to the split. Average the two instances
of \eqref{eq:plus} and use \eqref{eq:gorient} for the two summands.
Zero summands need no test.
\end{proof}

\begin{lemma}\label{l:h}
If $A,B$ are perpendicular horizontal vectors with $|A|,|B|\le s_j$
and $|A+B|\le1$, two comparisons enforce
\begin{equation}\label{eq:right}
             |H(A+B)-H(A)-H(B)|\le2E_j .
\end{equation}
If $0\le a,b\le2^{-j}$, six comparisons enforce
\begin{equation}\label{eq:line}
             |H((a+b)u)-H(au)-H(bu)|\le6E_j .
\end{equation}
\end{lemma}
\begin{proof}
Starting at the negative endpoint in the definition of $H(A+B)$,
add $A$ and then $B$. The intermediate point lies on the same latitude
because $|A-B|=|A+B|$. The difference along the diameter is exactly
the sum of the differences along these two legs. Compare each leg with
the chord defining its $H$-value. Only the legs need to be short.

For the collinear addition, take $Q\perp u$ horizontal with
$|Q|=\sqrt{ab}$, and set $A=au+Q$, $B=bu-Q$. Then $A\perp B$.
Apply \eqref{eq:right} to $(A,B)$, $(au,Q)$ and $(bu,-Q)$.
The terms $H(Q)$ and $H(-Q)$ cancel. The largest leg has length
\[
       \max\{\sqrt{a(a+b)},\sqrt{b(a+b)}\}
                 \le\sqrt2\,2^{-j}\le s_j .
\]
This also permits a diameter of length one when $j=1$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,scale=.94]
\begin{scope}[shift={(-3.9,0)}]
\coordinate (O) at (0,0);
\coordinate (V) at (76:1.6);
\coordinate (B) at (2.4,0);
\coordinate (P) at ($(B)+(V)$);
\pgfmathsetmacro{\thetaout}{2*atan((1.6-2.4)/(1.6+2.4)*tan(38))}
\coordinate (A) at (\thetaout:1.6);
\draw[black!45] (O) circle(1.6);
\draw[black!55] (-1.85,0)--(2.65,0);
\draw[->,thick] (O)--(B) node[below] {$B$};
\draw[->,blue!65!black,very thick] (O)--(V) node[above] {$V$};
\draw[->,blue!65!black,very thick] (O)--(A) node[below right] {$V'$};
\draw[dashed] (O)--(P) node[right] {$V+B$};
\draw[densely dotted] (B)--(P)--(V);
\draw[black!80,->,shorten >=1pt] (V)--(A);
\fill (O) circle(1.5pt) node[below left] {$0$};
\end{scope}
\begin{scope}[shift={(3.4,-.83)}]
\coordinate (O) at (-2.35,0);
\coordinate (R) at (2.35,0);
\coordinate (Q) at (-.65,0);
\coordinate (T) at (-.65,{sqrt(1.7*3)});
\draw[black!45] (R) arc(0:180:2.35);
\draw[blue!65!black,very thick,->] (O)--(T);
\draw[blue!65!black,very thick,->] (T)--(R);
\node[blue!65!black] at (-1.24,.83) {$A$};
\node[blue!65!black] at (.63,.87) {$B$};
\draw[thick,->] (O)--(Q) node[midway,below] {$au$};
\draw[thick,->] (Q)--(R) node[midway,below] {$bu$};
\draw[dashed,->,shorten >=3mm] (Q)--(T) node[pos=.62,right] {$Q$};
\draw ($(Q)+(.17,0)$)--($(Q)+(.17,.17)$)--($(Q)+(0,.17)$);
\draw ($(T)!2mm!(O)$)--($($(T)!2mm!(O)$)+($(T)!2mm!(R)$)-(T)$)--($(T)!2mm!(R)$);
\end{scope}
\end{tikzpicture}
\caption{On the left, the common translation $H=(V'-V)/2$ is found
by reflection in the plane $D^\perp$ (Lemma~\ref{l:move}).
On the right, the altitude $|Q|=\sqrt{ab}$ turns one collinear
addition into three perpendicular additions (Lemma~\ref{l:h}).}
\label{fig:both}
\end{figure}

\subsection{Two orders for the binary digits}

Only the finitely many arguments used in a calculation require tests.
Consider the three choices
\[
                  F(t)=G(t),\qquad F(t)=H(te_2),\qquad F(t)=H(te_3)
                  \qquad(0\le t\le1).
\]
They all vanish at zero. By Lemmas~\ref{l:g} and \ref{l:h} we can enforce
\begin{equation}\label{eq:scalar}
 |F(a+b)-F(a)-F(b)|\le\eta_j:=6E_j
               \quad (0\le a,b\le2^{-j})
\end{equation}
using at most $6C_j$ rays. In particular, for $a,b\in[0,1]$ three
additions at $j=1$, doubling $a/2$ and $b/2$ and adding them, give
\begin{equation}\label{eq:midpoint}
       \left|F\left(\frac{a+b}{2}\right)
           -\frac{F(a)+F(b)}2\right|\le2\eta_1 .
\end{equation}

\begin{prop}\label{p:scalar}
Put $r=\lceil\log_2 N\rceil$. For each $x\in[0,1]$, at most
$12\sum_{j=1}^N C_j+18r C_1+600$ rays beyond the common chain
suffice to enforce
\begin{equation}\label{eq:binary}
                   |F(x)-xF(1)|\le37 E_1 .
\end{equation}
\end{prop}
\begin{proof}
Write $A(x)=F(x)-xF(1)$. The endpoints are immediate. For $x<1$
write $x_1=x$ and, taking the terminating expansion at dyadic points,
\[
       x_j=\epsilon_j2^{-j}+x_{j+1},\qquad
       \epsilon_j\in\{0,1\},\qquad 0\le x_{j+1}<2^{-j}.
\]
At place $j$ double $2^{-j}$ and, if $\epsilon_j=1$, add $2^{-j}$
to $x_{j+1}$. The doubling equations give
\[
       |A(2^{-j})|\le\sum_{i=1}^j2^{-(j-i+1)}\eta_i .
\]
In adding the selected powers from smallest to largest, the total
coefficient of each $\eta_i$ in this display is at most one. The
additions themselves cost at most another $\sum_j\eta_j$.

The remainder satisfies $x_{N+1}<2^{-N}=4^{-L}/4$.
For the mean both arguments are covered by \eqref{eq:tiny}. For a
difference the same holds since $\tau(D)\le |D|^2/2$. Positivity
gives $|F(x_{N+1})|\le B_L$ in either case. Two final descents cost
at most $600$ rays. As $|F(1)|\le1$, we have proved
\begin{equation}\label{eq:rough}
              |A(x)|\le12\sum_{j=1}^N E_j+B_L+2^{-N}.
\end{equation}

This calculation uses short chords for the small terms, but it adds
the errors of all the digits. We can afford to treat a few leading
digits in the reverse order. Put $b=\lfloor2x\rfloor$ and $y=2x-b$.
Since $x=(b+y)/2$ and $A(b)=0$, \eqref{eq:midpoint} gives
\[
                     |A(x)|\le 2\eta_1+\half |A(y)|.
\]
Repeat this step $r$ times and perform \eqref{eq:rough} only at the
remaining argument. The accumulated error of the leading digits is
at most $4\eta_1$, and the last calculation has coefficient at most
$1/N$. Since $E_j\le E_1$ and $B_L+2^{-N}\le E_1$, this gives
$(24+12+1)E_1$. The two orders use at most two additions at each
scale and three more at scale one for each leading digit.
\end{proof}

\subsection{The calibrations and their cost}

We now prove Theorem~\ref{th:stable}. If $z\perp e$ we use the
equatorial test, and at $z=e$ we use the calibration. Otherwise put
$X=X_z=X(t,u)$ and $D=X-RX$ as in \eqref{eq:recovery}.
That formula and \eqref{eq:gorient} give
\begin{equation}\label{eq:base}
              |p(z)-G(t)-\half H(D)|\le E_1/2+3\delta .
\end{equation}
The calculation of $G(t)$ is the same with either set of calibrations.
Since $G(1)=P(e)$, \eqref{eq:binary} gives $|G(t)-t|\le37E_1+\delta$.

\paragraph{Two calibrated bisectors.}
For $i=2,3$ the endpoints defining $H(e_i)$ correspond to
$[e+e_i]$ and $[e-e_i]$. They are complementary, so calibration at
$b_{1i}$ and \eqref{eq:comp} give $|H(e_i)|\le5\delta$.
Write $D/2=d_2 e_2+d_3 e_3$. We halve the displacement before
resolving it into coordinates, since either coordinate of $D$ itself
could be too large for \eqref{eq:right}. By \eqref{eq:line} and
\eqref{eq:right},
\[
       |\half H(D)-H(D/2)|\le3E_1,\qquad
       |H(D/2)-H(d_2e_2)-H(d_3e_3)|\le2E_1 .
\]
Together with \eqref{eq:base} this gives the decomposition needed
in Section~\ref{s:uniform}. In fact $E_1/2+3\delta+5E_1\le6E_1$, so
\begin{equation}\label{eq:decomp}
 \left|p(z)-t-\big(G(t)-t\big)-\sum_{i=2}^3 H(d_i e_i)\right|
                       \le 6 E_1 .
\end{equation}
Using oddness and \eqref{eq:binary} at $|d_i|$ now gives
\[
          |p(z)-t|\le(6+3\cdot37)E_1+11\delta\le120E_1 .
\]
Since $L=2n+13$ and $h_1=3+\lceil\log_2(2n+17)\rceil$, this implies
\eqref{eq:bound}.

\paragraph{The pole alone.}
Both endpoints defining $H(D')$ have height $O(|D'|^2)$.
By positivity their sum bounds the absolute difference.
We halve $D$ until this quadratic bound offsets the cost of doubling back.

Put $\Estar=4\cdot2^{-L}+2000\delta$. For $m=k$ or $2k$ we have
\begin{equation}\label{eq:weighted}
                 \sum_{j=1}^m 2^{j-m-1} E_j\le\Estar .
\end{equation}
Indeed $N/m\le4+20/k<16$ and $m/j\le2^{m-j}$, so
$h_j\le4+\log_2(N/j)\le8+m-j$. The weighted sum of the $h_j$
is at most $9$.

Apply \eqref{eq:line} with both lengths equal to $2^{-j}|D|$,
for $1\le j\le k$. Multiplying by $2^{j-1}$ and summing gives
\begin{equation}\label{eq:halfchain}
       |H(D)|\le2^k|H(2^{-k}D)|+6\cdot2^k\Estar .
\end{equation}
Put $a=\tau(2^{-k}D)\le4^{-k}$ and $a_j=2^{2k-j}a$ for $0\le j\le2k$.
Apply \eqref{eq:gadd} with $u$ in place of $e_2$ throughout its proof.
As $a_j\le2^{-j}$, doubling $a_j$ gives
\[
 G(a,u)\le 4^{-k}G(a_0,u)+
      \sum_{j=1}^{2k}2^{j-2k-1}(E_j+4\delta)
                    \le4^{-k}+\Estar+4\delta .
\]
With $u=D/|D|$, positivity gives $|H(2^{-k}D)|\le2G(a,u)$.
Combining this estimate with \eqref{eq:halfchain} and \eqref{eq:base}
gives
\begin{align*}
 |p(z)-t| &\le 38E_1+2^{-k}+2^k(4\Estar+4\delta)\\
           &\le 2^{-k}+11\cdot 2^k\Estar .
\end{align*}
For the last inequality, $h_1\le k+5$ gives $E_1\le2^{k-3}\Estar$
for $k\ge3$. Substituting $k=n+2$, $L=2k+9$ proves \eqref{eq:pole}.

\paragraph{Counting the rays.}
In the bisector case the three uses of Proposition~\ref{p:scalar}
and the nine initial chord comparisons cost at most
\[
                  36\sum_{j=1}^N C_j+(54r+9)C_1+1800 .
\]
The pole case uses one scalar calculation and at most $12\sum_j C_j$
further rays for both chains of doublings, so the same bound suffices.
Allow $2000N$ rays for the common chain, endpoints, reference rays
and remaining complement tests. As $C_1\le2300+100r$,
\[
 (54r+9)C_1\le (54r+9)(2300+100r)\le 50\,000\cdot2^{r-1}<50\,000N .
\]
The middle inequality holds at $r=5$ and its left side grows by a
factor less than two at each increment of $r$. This and \eqref{eq:sum}
prove the count in Theorem~\ref{th:stable}.
Taking $\delta=0$ completes the proof of Theorem~\ref{th:main}.

\begin{cor}[Fixed dimension]\label{co:higher}
In each fixed dimension $d\ge3$, real or complex, with normalization
on orthonormal bases and only $p(e)=1$ prescribed, the minimum table
size for each fixed $z$ with $0<t(z)<1$ is
$\Theta_d(\log(1/\eps))$. The worst-case minimum has the same order.
\end{cor}
\begin{proof}
Choose the phase of a target representative so its coefficient along
$e$ is nonnegative. Complete $e$ to an orthonormal basis in which this
representative is a real combination of the first two vectors. Work in
the real span of the first three. Include the basis and append the
last $d-3$ rays to every triple. They have probability zero by the
basis through $e$. This gives the upper bound.

For the lower bound repeat Lemma~\ref{l:vertex} with row norm at most
$\sqrt d$. The pole perturbation still works with
$v=P_z e-t(z)e$ and $g(x)=\operatorname{Re}\langle v,P_xe\rangle$,
since the projections of any orthonormal basis sum to the identity.
\end{proof}

\section{An explicit signed contraction}\label{s:signed}

We turn to Theorem~\ref{th:signed}. The function $f$ now has triple
sum zero and vanishes on $\A$. Adjoin the three rays $[e_i-e_j]$
for $i<j$, and call the resulting nine rays $\Z$. Each added value is
zero by the triple containing $b_{ij}$ and the remaining coordinate axis.

We shall construct at a ray $u$ a finite set of tests with the following
property. If $f(u)>0$, some tested value is greater than $C f(u)$,
where
\[
                           C=1+\frac{3}{20\,000}.
\]
The tests depend only on $u$. Near a body diagonal of the cube
the comparison with the closest zero is inconclusive. An exact
identity at the diagonal will supply the missing gain.

\subsection{Comparisons near a maximum}

For a unit pole $u$ choose a quarter-turn $J_u$ about $u$. Whenever
$m=f(u)>0$ put
\begin{equation}\label{eq:sym}
             h_u(x)=\frac{f(x)+f(J_ux)+m}{3m}.
\end{equation}
We use $h_u(x)$ only when both $x$ and $J_ux$ are in the table.
This is a normalized version of the symmetrization in
\cite[\S6, Step~2]{CKM}. Each triple used for $h_u$ is included together
with its rotated copy for $f$. Hence $h_u$ has triple sum one,
$h_u(u)=1$, and $h_u(r)=0$ on the equator by the triple $(u,r,J_ur)$.

At an interior ray $x$ write $x^*$ for the ray corresponding to
$u-P_xu$ on the sphere of diameter $[0,u]$. If $r=[u\times x]$,
include $(x,x^*,r)$, its rotated copy and $(u,r,J_ur)$. It follows that
$h_u(x)+h_u(x^*)=1$. Suppose that $f\le Rm$ on all rays used,
with $R\ge1$. Then
\begin{equation}\label{eq:beta}
             h_u\le1+\beta,\qquad \beta=\frac{2(R-1)}3 .
\end{equation}
A complement test then gives $h_u\ge-\beta$ wherever needed.
In the point notation of Section~\ref{s:sphere}, omit zero steps.
For a tangent step $A\to B$, insert the triple $B,A-B,u-A$
and its rotated copy, and test the complements of $A$ and $A-B$.
Subtracting the complement identity for $A$ from the triple sum gives
\[
      h_u(A)=h_u(B)+h_u(A-B),\qquad h_u(B)\le h_u(A)+\beta .
\]

In one round of the comparison the current ray
$x$ has height $t$ relative to $u$. Choose a parent $p_0$ at height
$2s\le1$ with the azimuth of $x$, and split it into two children at
height $s$. Their azimuths differ from that of $x$ by $\pm\alpha(s)$, where
\[
                  \alpha(s)=\arccos\sqrt{\frac{1-2s}{2-2s}}.
\]
At $2s=1$ take opposite azimuths offset by $\pm\pi/2$ from that of $x$.
If $l$ tangent steps suffice for each comparison, addition of the two
inequalities gives
\begin{equation}\label{eq:round}
\begin{aligned}
 h_u(x)&\le\half h_u(p_0)+l\beta &&(s>t),\\
 h_u(x)&\ge\half h_u(p_0)-l\beta &&(s<t).
\end{aligned}
\end{equation}
In the first line we descend from each child to $x$. In the second
we descend from $x$ to each child. To continue, we may keep the parent
or substitute $h_u(p_0)=1-h_u(p_0^*)$ and reverse the direction of
the required bound. All choices can be specified by heights alone.

\subsection{The nine zeros and the body diagonal}

Apply a signed permutation of the coordinates to put $u=(a,b,c)$ with
$a\ge b\ge c\ge0$. This preserves $\Z$. We work in these coordinates
and carry the constructed rays back by the inverse permutation with
signs. Put
\[
 q=\max_{v\in\Z}|u\cdot v|^2
       =\max\{a^2,(a+b)^2/2\},\qquad d=(1,1,1)/\sqrt3 .
\]
To see where the difficulty lies, suppose $f\le Cm$ on the tested
rays. At a maximizing zero $v$ we have $h_u(v)\le(1+C)/3$,
which is just above $2/3$. We would like to contradict this by
bounding $h_u(v)$ from below by a number close to its height $q$.
At $u=d$ the height itself is only $2/3$. The following estimate
localizes the difficulty. All terminating decimals are exact.

\begin{lemma}\label{l:cover}
If $q<0.69$, then $1-(u\cdot d)^2<0.003$.
\end{lemma}
\begin{proof}
We have $a+b<1.175$ and $a<0.831$. The convex polynomial
$x^2+2(1.175-x)^2$ is less than one at $0.621$ and $0.831$,
whereas at $a$ it is at least $a^2+b^2+c^2=1$. Thus $a<0.621$.
Using $b\le\min(a,1.175-a)$ on the two sides of $a=1.175/2$ gives
$a^2+b^2\le0.621^2+0.554^2$ and hence $c>0.554$. Therefore
\[
 1-(u\cdot d)^2
   =\frac{(a-b)^2+(b-c)^2+(a-c)^2}{3}
   \le\frac{2(a-c)^2}{3}<0.003 .
\]
\end{proof}

The next identity transfers a large value at the diagonal to a ray
near a known zero. Fix $J_d x=(d\cdot x)d+d\times x$.
For cyclic $(i,j,k)$ put
\[
        v_i=[e_j+e_k],\qquad r_i=[e_j-e_k],\qquad y_i=J_dv_i .
\]

\begin{lemma}\label{l:diagonal}
A fixed collection of triples enforces
\begin{equation}\label{eq:diagonal}
                       \sum_{i=1}^3 f(y_i)=3f(d).
\end{equation}
For each $i$ there is a $w_i\in\Z$ with $|w_i\cdot y_i|^2>0.912$.
\end{lemma}
\begin{proof}
Since $r_i\perp d$, the triple $(d,r_i,J_dr_i)$ gives
$f(J_dr_i)=-f(d)$. Rotating $(e_i,v_i,r_i)$ gives
$f(y_i)+f(J_de_i)=f(d)$. Sum over $i$ and use the triple of rotated
axes. For $i=3$ take $w_3=b_{23}$ and compute
\[
               |w_3\cdot y_3|^2=
               \left(\frac23+\frac1{2\sqrt3}\right)^2>0.912 .
\]
Cycle the coordinates for the other two rays.
\end{proof}

\subsection{A uniform gain and the finite tree}

\begin{prop}\label{p:increase}
At each $u$ one can insert at most $13\,000$ rays, in addition to
$\Z$ and $u$, so that if $f(u)>0$ then some inserted ray $y$ satisfies
$f(y)>C f(u)$.
\end{prop}
\begin{proof}
Write $m=f(u)>0$ and suppose $f\le Cm$ throughout the tests.
In \eqref{eq:beta} at $u$ this gives $\beta=1/10\,000$.
We treat the two regions of Lemma~\ref{l:cover} separately.

\paragraph{A zero of height at least $0.69$.}
Choose $v\in\Z$ attaining $q\ge0.69$. Since $m>0$, $u\ne v$.
The complement $x=v^*$ has height at most $0.31$ and satisfies
\[
                    h_u(x)=1-h_u(v)\ge (2-C)/3
\]
by $f(v)=0$. To bound the same value from above, start at $x$ and
use \eqref{eq:round} seven times with $l=64$. After each of the first
four rounds pass to the complement of the parent. In the next two
keep the parent. The last parent is $u$. The table lists the current
height, the chosen child height and an upper bound $A$ on $\alpha(s)$
in radians.
\[
\begin{array}{ccccc}
 \hline
 \text{Round}&\text{Bound needed}&t&s&A\\
 \hline
 1&\text{upper}&\le0.310&0.315&1.1\\
 2&\text{lower}&0.370&0.365&1.1\\
 3&\text{upper}&0.270&0.275&1.1\\
 4&\text{lower}&0.450&0.443&1.3\\
 5&\text{upper}&0.114&0.117&1.1\\
 6&\text{upper}&0.234&0.240&1.1\\
 7&\text{upper}&0.480&0.500&\pi/2\\
 \hline
\end{array}
\]
For the first six
rows use $\cos A\le1-A^2/2+A^4/24$ to compare with $\cos\alpha(s)$.
With $t_-=\min(t,s)$ and $t_+=\max(t,s)$, substitution in each row
gives
\[
 \frac{t_-(1-t_+)}{t_+(1-t_-)}
           \le (1-A^2/128)^2 .
\]
In the first row it suffices to set $t=0.310$, and in the last one
may use $\pi^2<10$. The smallest difference between the right and
left sides occurs in row four and exceeds $0.00169$.
Taking square roots and using
$1-A^2/128\le\cos^{64}(\alpha(s)/64)$ verifies Lemma~\ref{l:spiral}.
Each passage to a complement introduces a constant and a minus sign.
Substitution in \eqref{eq:round} gives
\[
 h_u(x)\le\frac12-\frac14+\frac18-\frac1{16}+\frac1{128}
              +64\beta\sum_{j=0}^6 2^{-j}
          =\frac{41}{128}+127\beta <\frac{2-C}{3}.
\]
The lower bound exceeds this upper bound by exactly $13/48\,000$.

\paragraph{A pole close to the diagonal.}
Suppose $q<0.69$. We first show $f(d)>0.971m$, which is immediate
if $u=d$. Otherwise start at $d^*$, of height $t<0.003$ by
Lemma~\ref{l:cover}. Use six upper bounds in \eqref{eq:round} with
$s=9t/8$, keeping the parent each time, so the height is multiplied
by $9/4$. Finish with $s=1/2$. Eight steps per comparison suffice.
Indeed in the first six rounds
\[
 s<0.003(9/4)^5(9/8)<0.195,\qquad
 \alpha(s)<0.93,\qquad
 \frac{\rho(s)}{\rho(t)}\le\sqrt{8/9}<1-0.93^2/16 .
\]
The angle bound follows from the same quartic estimate for cosine.
In the last round $t<0.39$, so the ratio is at most
$\sqrt{0.39/0.61}<1-\pi^2/64$. Thus $h_u(d^*)\le1/128+16\beta$.
Since $f(J_ud)\le Cm$, the definition of $h_u$ gives
\[
                 f(d)\ge\big(2-C-3(1/128+16\beta)\big)m>0.971m .
\]

Insert the triples of Lemma~\ref{l:diagonal} and the following tests
at \emph{all three} $y_i$. By \eqref{eq:diagonal} there is an index
with $f(y_i)\ge f(d)$. Use $y=y_i$ as pole and write $w=w_i$,
\[
                R=\frac{Cm}{f(y)},\qquad
                1\le R<\frac C{0.971}<\frac{33}{32},\qquad
                \beta_y=\frac{2(R-1)}3 .
\]
The complement of $w$ relative to $y$ has height below $0.088$.
Use two upper rounds with $(s,l)=(1/8,2)$ and $(1/2,3)$, keeping
the first parent at height $1/4$. The two radius comparisons follow from
\[
 \sqrt{\frac{7\cdot0.088}{0.912}}<
       \frac{1+\sqrt{3/7}}2=\cos^2\frac{\alpha(1/8)}2,
 \qquad \sqrt{1/3}<\cos^3(\pi/6).
\]
The three-step comparison uses only the fixed angle $\pi/6$ before
the correction in Lemma~\ref{l:spiral}. We conclude that
\[
                 \frac34-\frac72\beta_y\le h_y(w)\le\frac{1+R}{3},
\]
where the upper bound uses $f(w)=0$. This forces $R\ge33/32$,
a contradiction.

\paragraph{The number of tests.}
A complement test uses at most six rays besides the pole, including
rotated copies. A split uses at most ten. For an interior parent take the parent,
its complement, their equatorial ray and the two children before
rotation. At the pole use the two complementary children and their
common equatorial ray, together with the rotated copy and the
equatorial test. A tangent step uses at most fourteen. Before rotation take
the starting point and its complement and equatorial ray, the end point,
and the difference with its complement and equatorial ray. This supplies
the lower bound $-\beta$ on the difference. The first case therefore
uses at most $7(2\cdot14\cdot64+16)+8<13\,000$ rays.
In the second case there are seven rounds of at most eight steps per
comparison and six rounds of at most three, with fewer than $100$
additional rays for complements, poles and the fixed triples.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:signed}]
Start at $z$ at depth zero. At each node of depth less than $4700$
insert the entire configuration of Proposition~\ref{p:increase},
taking each inserted ray as a possible child. A node in $\Z$ can
be left terminal. Use one variable for each ray throughout the tree.
If $f(z)>0$, a branch reaches a value greater than $C^{4700} f(z)$.
Since
\[
        4700\log C\ge4700\cdot3/20\,003>0.7>\log 2 ,
\]
this proves the assertion for positive values. The same table works
for $-f$. The geometric sum of the numbers of nodes gives the stated
bound after adjoining $\Z$. Additional distinct rational directions
can be inserted to make the cardinality constant.
\end{proof}

For a bounded frame function on all real rays, subtract the quadratic
form matching its values on $\A$. The axes determine the diagonal
entries and the bisectors determine the off-diagonal entries. The
remaining function has zero triple sum and vanishes on $\A$.
Taking the supremum in Theorem~\ref{th:signed} makes its norm at most
half itself. On a finite table we can use the same contraction without
taking a global supremum, as we now show.

\section{Linear stability with two calibrated bisectors}\label{s:uniform}

The factor $h_1$ in \eqref{eq:bound} comes from the longest chords.
The signed contraction allows us to absorb it. One difficulty remains.
Each contraction replaces a single target by many new targets.
Carrying out a binary calculation for each of them would spoil the
linear bound in $n$. We shall average their arguments first, leaving
at most six binary calculations.

\begin{proof}[Proof of Theorem~\ref{th:uniform}]
Fix an integer $n\ge1$, to be chosen at the end. Use the parameters
of \eqref{eq:hj}, put $h=h_1$ and write $f=p-t$.
Insert the equatorial tests for $e_2,e_3,b_{23}$, so that
$|f|\le2\delta$ on $\A$ under the three calibrations in the theorem.
In this proof all implied constants are absolute. They may depend
on the size bound for Theorem~\ref{th:signed}.

\paragraph{A rational identity.}
On $W(u)$ let $B$ consist of its triple incidence rows and the six
coordinate rows for $\A$. Theorem~\ref{th:signed} says that evaluation
at $u$ on $\ker B$, with the supremum norm, has norm at most $1/2$.
Extend this functional to the whole coordinate space with the same
norm. Its coefficient vector $c$ has $\ell^1$-norm at most $1/2$.
The difference between evaluation and the extension annihilates
$\ker B$, so for some $b$ we have
\begin{equation}\label{eq:identity}
            \mathbf e_u=c+B^{\mathsf T}b,\qquad \|c\|_1\le1/2 .
\end{equation}
The denominator estimate of Lemma~\ref{l:vertex} has a second use
here. Put $m=|W(u)|$ and let $K$ be the bound in Theorem~\ref{th:signed}.
Write $c=c^+-c^-$ and $b=b^+-b^-$ with nonnegative parts. Adjoin
the equation
\[
               \mathbf1^{\mathsf T}(c^++c^-)+s=1/2,\qquad s\ge0 .
\]
Together with the vector equation in \eqref{eq:identity} this gives
$m+1$ independent rows, since the $c^+$ columns and the slack column
span $\R^{m+1}$. Choose a feasible solution with minimal support.
The columns in its support are independent, since otherwise moving along a
dependence until one positive entry vanishes reduces the support.
Complete these columns to a basis.

Each column has norm at most $\sqrt3$. The absolute determinant of
the basis is therefore at most $J=\lceil3^{(K+1)/2}\rceil$.
Doubling the right side gives an integral vector of norm $\sqrt5$.
Cramer's rule, applied also to the numerator determinants, gives
\[
 D_0c\in\mathbb Z^m,\qquad \|b\|_1\le M,\qquad
 D_0=2\,\operatorname{lcm}(1,\ldots,J),\quad
 M=\tfrac12(K+1)\sqrt5\,3^{K/2}.
\]
These constants are independent of the ray and the precision. A
feasible basis can be chosen by enumerating the bases in a fixed order.
Only the incidences enter this choice.

Since $\|Bf\|_\infty\le2\delta$, \eqref{eq:identity} replaces $f(u)$ by
a sum of $f$-values with total absolute coefficient at most $1/2$
and error at most $2M\delta$. Starting at $z$, do this at every term
for $R=\lceil2\log_2 h\rceil$ generations, inserting all the tables
used. Products of coefficients along the branches give
\begin{equation}\label{eq:leafsum}
 \left|f(z)-\sum_\ell \alpha_\ell f(y_\ell)\right|\le4M\delta,
 \qquad \sum_\ell|\alpha_\ell|\le2^{-R},\qquad
 D_0^R\alpha_\ell\in\mathbb Z .
\end{equation}
Indeed the total absolute coefficient at depth $i$ is at most $2^{-i}$,
so the errors sum geometrically. Repeated occurrences of a ray may be
kept separate in this calculation.

\paragraph{Six lists of real numbers.}
Define three functions on $[0,1]$ by
\[
          F_0(x)=G(x)-x,\qquad F_i(x)=H(xe_i)\quad(i=2,3).
\]
We insert tests only for the arguments needed below.
Each function vanishes at zero. Subtracting a linear function changes
neither the midpoint error in \eqref{eq:midpoint} nor the left side of
\eqref{eq:binary}, so both estimates apply to $F_0$ as well.
At each leaf use \eqref{eq:decomp} and oddness to write $f(y_\ell)$
as a sum of at most three signed values of the $F_i$ with error
at most $6E_1$. At the pole use $F_0(1)$ and at the equator use
$|f(y_\ell)|\le2\delta$. This costs $O(h)$ rays per leaf, with the
common chain inserted once. The error in \eqref{eq:leafsum} increases
by at most $6\cdot2^{-R}E_1$.

For each function and each sign form one list. If a term $F_i(a)$
has coefficient $\lambda$, enter $a$ exactly $D_0^R|\lambda|$ times
in the list of the appropriate sign. The total number of entries is
at most $3D_0^R2^{-R}$. Pad each nonempty list with zeros to the next
power of two, leaving a power of two unchanged. This preserves the
sum of function values. For a padded list of length $m$ let $\bar a$
be the mean of its arguments, including the zeros.

Pair the arguments, replace each pair by its mean, and repeat.
At a given level the average of the function values changes by at
most $2\eta_1$ by \eqref{eq:midpoint}. Thus
\[
 \left|\frac1m\sum_{j=1}^m F_i(a_j)-F_i(\bar a)\right|
                     \le2\eta_1\log_2 m .
\]
A single use of Proposition~\ref{p:scalar} at $\bar a$ bounds
$|F_i(\bar a)|$ by $37E_1+5\delta$. Indeed $|F_0(1)|\le\delta$.
For $i=2,3$ both rays $[e\pm e_i]$ and the remaining coordinate
axis belong to $\Z\subset W(z)$. Their triple and the calibrations
give $|F_i(1)|=|H(e_i)|\le5\delta$ as in Section~\ref{s:recover}.
The absolute coefficient of this average is $m/D_0^R$. After padding,
these coefficients sum to at most $6\cdot2^{-R}$, so $m\le D_0^R$
since $R\ge3$. Using $\eta_1=6E_1$ and $37E_1+5\delta\le38E_1$
in \eqref{eq:leafsum} gives
\begin{equation}\label{eq:uniform}
 |p(z)-t(z)|\le4M\delta+2^{-R}(234+72R\log_2 D_0)E_1 .
\end{equation}
Put $A=234+72\lceil\log_2 D_0\rceil$. Since $h\ge8$, $R\le h$ and
$2^R\ge h^2$, the last term is at most
$AE_1/h\le A(2^{-L}+240\delta)$.

\paragraph{The total size.}
The signed substitutions and the initial comparisons at all leaves
use $O(K^R h)$ rays. The midpoint tests cost $O(D_0^R h)$, because
a list of length $m$ has $m-1$ pairs over all levels.
For each $Q\in\{K,D_0\}$ we have
$Q^R h\le Qh^{1+2\log_2 Q}=o(N)$, since $h=O(\log N)$.
The exponent can be very large. This is an asymptotic size bound.
The common chain and at most six scalar calculations use $O(N)$ rays.
All multiplicities and all arguments are determined by the geometry
and the precision alone. Take
$n=\lceil\log_2(1/\eps)\rceil+\lceil\log_2 A\rceil$ in
\eqref{eq:uniform}. Then $A2^{-L}\le\eps$, which proves the result
with $A_1=4M+240A$.
\end{proof}

At $z=[e_1-e_2]$ we have $t(z)=1/2$. Changing just this value by
$\delta\le1/2$ preserves all six reference values and changes each
triple sum by at most $\delta$. Thus imposing the triple conditions on all
rays would still leave an error of the linear order attained in
Theorem~\ref{th:uniform}. With the pole alone the rotated pure state
in Section~\ref{s:first} already gives a square-root error with no
residual at all in the triple sums.

\end{document}